\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1in,vmargin=0.9in]{geometry}
\usepackage{hyperref}
\hypersetup{hidelinks,pdftitle={Link overlap under vanishing disorder noise in the Edwards-Anderson model},pdfauthor={Yan Ru Pei},pdfkeywords={spin glass, disorder chaos, link overlap, Hermite expansion}}
\newcommand{\E}{\mathbb E}
\newcommand{\Z}{\mathbb Z}

\newcommand{\DOI}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator{\Var}{Var}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\title{\bfseries Link overlap under vanishing disorder noise\\in the Edwards--Anderson model}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 12, 2026\\[4pt]\small\DOI{10.5281/zenodo.25131342}}
\begin{document}
\maketitle
\begin{abstract}
Take two zero-field Edwards--Anderson systems with standard Gaussian couplings of correlation $r_L$ on corresponding edges, independently across edges. On a free square of side $L$ we prove mean-square convergence of the link overlap when $r_L\to1$ and $(1-r_L)\log L\to\infty$. The average includes thermal and disorder fluctuations. Each temperature is fixed and can be positive or zero. We identify the limit from the stationary laws of single samples at common disorder. In dimension $d\ge2$ the sufficient condition is $(1-r_L)(\log L)^{\log_d 2}\to\infty$. The main estimate bounds the Hermite mass of a bond expectation on low degrees involving distant couplings. We mark the same free energy coefficient at each of its edges. Missing a range of distances at a mark costs a boundary concentration estimate, while meeting the successive ranges forces repeated splitting of the support.
\end{abstract}

\section{The limit as the two disorders approach one another}

Let $\Lambda_L=\{1,\dots,L\}^d$, $d\ge2$, $V=L^d$, with internal nearest-neighbor edges $E_L$. Write $X_e(S)=S_xS_y$ at $e=xy$ for spins $S_x=\pm1$. Given independent standard Gaussians $J_e$, take free boundary conditions and probabilities proportional to
\[
 \exp\left(\beta\sum_{e\in E_L} J_e X_e(S)\right),\qquad 0<\beta<\infty.
\]
For $\beta=\infty$ choose uniformly among maximizers of the score in the exponent before scaling by $\beta$. Its bond variables are almost surely unique by continuity of the disorder. Let $m_e(J)$ be the conditional mean of $X_e$.

Extend the disorder to the full lattice. Write $b_e^\beta(J)$ for the conditional mean of $X_e$ given $J$ in the unique stationary joint law of the disorder and one Gibbs sample, or one ground configuration at zero temperature \cite[Theorem 1]{stationary}. This definition averages over any remaining choice of states. Write $e_i$ for the edge from the origin in positive coordinate direction $i$.

For two systems with inverse temperatures $\beta_1,\beta_2\in(0,\infty]$, let $(J^1_e,J^2_e)$ be standard Gaussian pairs of correlation $r\in[0,1]$, independent across edges. Draw the spins independently given the disorders. Define
\[
 Q_L=\frac1V\sum_{e\in E_L}X_e(S^1)X_e(S^2),\qquad
 q(r)=\sum_{i=1}^d\E[b^{\beta_1}_{e_i}(J^1)b^{\beta_2}_{e_i}(J^2)].
\]
Put $a=\log_2 d$ and $p=1/a$. Constants below can depend on the dimension and the fixed temperatures.

\begin{theorem}\label{main}
For $L\ge 2$ and $0\le r<1$,
\begin{equation}\label{qbound}
 \E|Q_L-q(r)|^2\le C\exp\left[-c\big((1-r)^a\log L\big)^{1/(1+a)}\right].
\end{equation}
The same estimate holds for the conditional mean of $Q_L$ given the disorders. In particular, if $r_L\to1$ and $(1-r_L)(\log L)^p\to\infty$, then $Q_L\to q(1)$ in mean square.
\end{theorem}

On the square one may take $1-r_L=(\log\log L)/\log L$ for large $L$. The center $q(1)$ uses independent samples from the stationary conditional laws at identical disorder. Whether this gives the same answer as setting $r=1$ first in the finite cubes requires a separate argument. For instance, two ground configurations of the same finite sample give $Q_L=d(1-1/L)$ almost surely. Theorem~\ref{main} only uses $r<1$. In particular it gives no conclusion on site order at common disorder.

Chatterjee \cite[Theorems 1.6 and 1.7]{chat} and Chen and Panchenko \cite[Theorem 1 and Example 4]{cp} treat the expectation or the thermal fluctuation about the disorder-dependent mean. Chen, Kim and Sen \cite[Theorem 1.3]{cks} give bounds for the site overlap. For fixed $r<1$ and positive temperatures, \cite[Theorem 1]{joining} covers arbitrary local observations. In two dimensions Dario, Harel and Peled \cite[Proposition 7.8]{dhp} compare spatial sums with weights chosen before a Gaussian part of the field is revealed. For Hermite expansions at zero temperature, Chatterjee \cite[Section 2.1]{ground} locates paths in the support for a spin pair and Basu Roy Chowdhury and Ganguly \cite[Section 2]{bcg} bound the size of the spectral sample for a distant pair. Our estimate concerns distant coordinates in the expansion of a single nearest-neighbor bond mean. We obtain a rate by approximating a prediction at each edge by a function of nearby noisy couplings. A second estimate controls even a direction of observation chosen using the entire noisy field.

\section{A bound at one range of distances}

For one system let $H_\alpha$ be the product orthonormal Hermite polynomials of $J$ and use hats for their coefficients. Write $|\alpha|=\sum_f\alpha_f$. Orient every edge in a positive coordinate direction and use sup distance between initial vertices for $\operatorname{dist}(e,f)$. For $s\ge2$ an integer put
\[
 A_e(s)=\{f:\operatorname{dist}(e,f)\le s\},\qquad
 n_s(e,\alpha)=\sum_{f\in A_e(s)}\alpha_f.
\]
Use $A_e(s)$ in the edge set at hand. Its cardinality is at most $C_d s^d$.

We record the concentration input. In a cube $P$ of side $R$ with fixed exterior neighbor spins $\tau$, include all edges $B$ meeting $P$. Sample the Gaussian disorder and then the spins with these pins. The variables $K_f=J_f X_f$ on $B$ have density proportional to
\[
 \frac{\exp(\beta\sum_{f\in B} K_f)}{Z_P^+(K)}\exp(-|K|^2/2),
\]
where $Z_P^+$ uses all plus pins. Indeed the gauge change by the sampled spins, including the pins, turns the partition function into $Z_P^+(K)$ for every sampled configuration. Thus this law is independent of $\tau$ and has potential of Hessian at least the identity by convexity of $\log Z_P^+$. For any bounded $D$-Lipschitz function $H(K)$ of internal edges with joint mean $h$,
\begin{equation}\label{pin}
 \E_J\max_\tau \mu_{P,J}^\tau |H(K)-h|
 \le C_d D R^{(d-1)/2}.
\end{equation}
Indeed the centered exponential moment at $t$ is at most $\exp(t^2D^2/2)$ by \cite[Lemma 3 and Section 3]{stationary}. Sum over both signs and all $2^{O_d(R^{d-1})}$ pin choices and optimize in $t$. At zero temperature take the limit at fixed $P$, using almost sure uniqueness with pins. All estimates through Section~\ref{locality} will be uniform in $\beta$.

Tile part of $\Lambda_L$ with disjoint cubes $P$ of side $R$, all at distance at least one from the complement, where $8(s+2)\le R\le L/4$. A regular tiling of the interior misses $O_d(VR/L)$ edges in the outer strips and $O_d(V/R)$ at seams. We use all anchors $e$ with $A_e(s)$ internal to their tile. The discarded fraction, in units of $V$, is at most $C_d(s/R+R/L)$. For each retained anchor let
\[
 h_e=\E[m_e\mid J_{A_e(s)},J_{E_L\setminus B}],
 \qquad
 l_e=\E[\mu^+_{P,J}(X_e)\mid J_{A_e(s)}].
\]
Thus $h_e$ integrates over $B\setminus A_e(s)$ while $l_e$ depends only on $A_e(s)$. In the following estimate, degree refers only to the Gaussian coordinates in $A_e(s)$.

\begin{lemma}\label{ann}
Let $\Pi_{e,k}$ project onto degree at most $k$ in these coordinates, with arbitrary dependence on the others. For $k\ge1$,
\begin{equation}\label{ann-eq}
 \frac1V\sum_{e\ {\rm retained}}\|\Pi_{e,k}(h_e-l_e)\|_2^2
 \le C_d\sqrt{k s^d/R}.
\end{equation}
\end{lemma}
\begin{proof}
Fix the disorder outside $B$. Write $g_e=h_e-l_e$, $w_e=T_{\exp(-1/k)} g_e$, using Gaussian averaging $T_\lambda f(z)=\E f(\lambda z+\sqrt{1-\lambda^2}G)$ only on $A_e(s)$ with an independent standard Gaussian vector $G$. Then $|w_e|\le2$ and the Euclidean Lipschitz constant is at most $C\sqrt{k}$, by differentiating the Gaussian density in a unit direction. For any vertex signs $\eta$ inside $P$, extended by plus signs, changing $J_{xy}$ to $\eta_x\eta_yJ_{xy}$ multiplies $m_e$ and the pinned mean by the sign on edge $e$. This change leaves the exterior disorder fixed and preserves the integrated Gaussian variables in law. Thus $g_e$ and $w_e$ transform by the same sign on changing just the arguments in $A_e(s)$ according to $\eta$. For $w_e$ this holds everywhere in its Gaussian arguments by continuity. In particular
\[
 w_e(J_{A_e(s)})X_e(S)=w_e(K_{A_e(s)}).
\]
Use $H(K)=\sum_e w_e(K_{A_e(s)})$ over the retained anchors of this tile. Each edge belongs to at most $C_d s^d$ neighborhoods, so Cauchy--Schwarz gives $D\le C_d\sqrt{k R^d s^d}$. The pinned center is $\sum_e\E_{J_B}w_e(J_{A_e(s)})l_e$. The corresponding expectation in the full cube, averaging over $J_B$, replaces $l_e$ by $h_e$. Conditional on the exterior spins at fixed disorder, the interior has the pinned law, so the absolute difference is bounded by \eqref{pin}. On the other hand the difference is
\[
 \sum_e\langle g_e,T_{\exp(-1/k)}g_e\rangle_{J_{A_e(s)}}
 \ge \exp(-1)\sum_e\|\Pi_{e,k}g_e\|_{2,J_{A_e(s)}}^2
\]
by Hermite expansion. Average over the exterior and sum over tiles.
\end{proof}

\section{Locality of low Hermite degrees}\label{locality}

For the next step an estimate only at the original bond would lose much of the range in Theorem~\ref{main}. Differentiating a common potential lets us apply Lemma~\ref{ann} at every point in the support of the same coefficient.

\begin{theorem}\label{hermite}
For $2\le D\le L$ and integers $k\ge1$,
\begin{equation}\label{tail}
 \frac1V\sum_{e\in E_L}\ \sum_{\substack{|\gamma|\le k\\
 \operatorname{supp}\gamma\not\subset A_e(D)}}
 \widehat m_e(\gamma)^2
 \le C_d\exp(-c_d\log D/k^a).
\end{equation}
\end{theorem}
\begin{proof}
Use the potential $F=\beta^{-1}\log Z$ at finite temperature and the maximum score at zero temperature. It is Lipschitz with weak derivatives $m_e$. Gaussian integration by parts gives
\[
 \widehat m_e(\alpha-\delta_e)=\sqrt{\alpha_e}\,\widehat F(\alpha)
 \quad(\alpha_e>0),
\]
where $\delta_e$ is the unit multi-index. Regard $\alpha$ as a collection of $|\alpha|$ marks at its edges, allowing repetitions. Its mass in the gradient is $|\alpha|\widehat F(\alpha)^2$. It suffices to bound this mass summed over $1\le|\alpha|\le k+1$ with support diameter greater than $D$.

Choose $n$ least with $2^n\ge2(k+1)$. For a parameter $t\ge1$ use integer radii
\[
 s_1=2,\qquad R_j=\left\lceil 64 e^t 2^{8j} s_j^d\right\rceil,\qquad
 s_{j+1}=16(R_j+2), \qquad 1\le j\le n .
\]
Then $\log(R_n+2)\le C_d t d^n\le C'_d t k^a$, by summing the recurrence with $\sum_{j\ge1} j d^{-j}<\infty$. Take $t=c_d\log D/k^a$ with $c_d$ small enough that $R_n+2\le D^{1/2}$. If $t<1$, the bound follows by increasing the constant since $\sum_e\|m_e\|_2^2\le dV$. In the remaining case $R_n+2<D/4$.

Call a marked edge $e$ deficient at level $j$ if
\begin{enumerate}
\item there is no mark at distance in $(s_j,R_j+2]$ from $e$, and
\item the total number of marks within distance $s_j$, counting multiplicities, is less than $2^j$.
\end{enumerate}
Let $b_j(\alpha)$ count deficient marks. For the multi-indices under consideration,
\begin{equation}\label{count}
 2^n\le |\alpha|+\sum_{j=1}^n 2^j b_j(\alpha).
\end{equation}
Indeed start with any mark at level $n$. A node at level $j$ requires $2^j$ units. If the distance range is occupied, split into two children at level $j-1$, one at the same mark and one at a mark in the range. Each child's descendants and charges lie within distance $\sum_{i<j}(R_i+2)<s_j/2$ of that child. Their regions are therefore disjoint. If the range is empty, take $2^j$ actual marks within $s_j$ if available, and otherwise charge $2^j$ to the deficient mark. This respects the stated distance bound for ancestors since $s_j<R_j+2$. At level zero use the single mark. The disjointness at each split prevents double counting.

Tile at $(s_j,R_j)$. Every marked edge has some mark at distance greater than $D/2$ by the diameter hypothesis. At a retained deficient edge, $\gamma=\alpha-\delta_e$ thus has a coordinate outside $B$, has none on $B\setminus A_e(s_j)$, and has degree at most $2^j$ on $A_e(s_j)$. Here every edge of $B$ is within $R_j+2$ of $e$. Consequently $\widehat m_e(\gamma)$ occurs unchanged in $\Pi_{e,2^j}(h_e-l_e)$, since $l_e$ has no exterior coordinates. By Lemma~\ref{ann} and the bound one on each discarded $\|m_e\|_2^2$,
\[
 \frac1V\sum_\alpha b_j(\alpha)\widehat F(\alpha)^2
 \le C_d\left(\sqrt{2^j s_j^d/R_j}+s_j/R_j+R_j/L\right)
 \le C_d e^{-t/2}2^{-3j},
\]
with the same restrictions on $\alpha$. For the last term use $R_j/L\le 1/R_j$. Now $|\alpha|\le 2^{n-1}$, so \eqref{count} bounds $|\alpha|$ by the weighted deficiency sum. Summing the last estimate with weights $2^j$ proves \eqref{tail}.
\end{proof}

\section{Prediction from noisy couplings}

For a single system observe $Y=\sqrt{1-u}\,J+\sqrt u\,G$, with $0<u\le1$ and $G$ an independent standard Gaussian field. Extend both fields to all edges and use the same formula there. Put
\[
 M_e(Y)=\E[X_e\mid Y]=T_{\sqrt{1-u}}m_e(Y),\qquad
 B_e(Y)=T_{\sqrt{1-u}} b_e^\beta(Y),
\]
where $T$ now averages on all coordinates. Write $\Phi(D,u)=(u^a\log D)^{1/(1+a)}$. The next result separates two effects of the observation. It locates the information in the conditional mean and controls fluctuations in a direction selected after seeing $Y$.

\begin{theorem}\label{predict}
For $X=(X_e)_{e\in E_L}$,
\begin{align}
 \frac1V\sum_{e\in E_L}\E|M_e-B_e|^2
 &\le C\exp(-c\Phi(L,u)),\label{pred}\\
 \frac1V\E\|\Cov(X\mid Y)\|_{\rm op}
 &\le C\exp(-c\Phi(L,u)).\label{cov}
\end{align}
Moreover for $2\le D\le L$,
\begin{equation}\label{near}
 \frac1V\sum_e\|M_e-\E[M_e\mid Y_{A_e(D)}]\|_2^2
 \le C\exp(-c\Phi(D,u)).
\end{equation}
Thus for any $Y$-measurable weights $w$ with $\|w\|_2\le\sqrt V$, the mean squared error of $V^{-1} w\cdot B$ as a predictor of $V^{-1}w\cdot X$ is at most $C\exp(-c\Phi(L,u))$.
\end{theorem}

\begin{proof}[Proof of \eqref{near} and \eqref{pred}]
The left side of \eqref{near} is the sum in \eqref{tail} over all degrees weighted by $(1-u)^{|\gamma|}$. More generally, replacing the weight by $\exp(-c_0u|\gamma|)$ for fixed $c_0>0$ gives the same bound with adjusted constants. Split at $k=\lceil(\log D/u)^{1/(1+a)}\rceil$, bounding the higher degrees by $d\exp(-c_0 u k)$. This proves \eqref{near}.

The corresponding estimate holds for $B_{e_i}$ in infinite volume, summed over $i$. Indeed for a fixed multi-index at a fixed set of offsets from an anchor in direction $i$, the average of the translated finite coefficients with normalization $1/V$ converges to the coefficient of $b_{e_i}^\beta$. To see this, root at a uniform vertex. Any local limit of the joint disorder and spins is stationary and has the Gibbs specification, or at zero temperature satisfies all finite-change inequalities, by passing each fixed interior test to the limit. The boundary fraction vanishes. Tightness follows from the fixed Gaussian marginal and compact spin space. Apply uniqueness \cite[Theorem 1]{stationary}, then truncate the Hermite test using Gaussian integrability. Missing translates can be filled with zero. Jensen's inequality for any finite set of coefficients followed by monotone convergence gives the assertion.

Choose $s=\lfloor L^{1/(8d)}\rfloor$, $R=\lfloor L^{1/2}\rfloor$ for large $L$. For the comparison on $A_e(s)$ use Lemma~\ref{ann} after integrating out the exterior. It bounds the squared distances of the local projections of $m_e$ from $l_e$ through degree $k$ by $C\sqrt{k s^d/R}$ on average over retained edges. The same bound holds with $b_e^\beta$ in place of $m_e$. Indeed apply the proof on each tile to a sample from the stationary joint law. The exterior couplings are independent of $J_B$ and the conditional spin law inside is pinned given all couplings and exterior spins. The stationary law is invariant under every prescribed finite sign change of couplings and spins. Indeed the finite free joint laws have this property away from the boundary, and in the uniform-root limit any given change is interior with probability tending to one. This gives the gauge covariance used for the weights.

Use $k=\lceil L^{1/8}\rceil$. The two local projections through degree $k$ are now close by a power of $L$ in averaged squared norm. Smoothing can only reduce that error, and the higher degrees after smoothing cost at most $C\exp(-uk)$. Discarded edges cost $O(s/R+R/L)$. Adding \eqref{near} and its infinite counterpart at $s$ gives \eqref{pred}. Here and below one can assume $\Phi(L,u)\ge1$, so $u\ge(\log L)^{-1/a}$, as otherwise the asserted bounds follow from boundedness.
\end{proof}

\subsection{The fluctuation left after prediction}

The following comparison uses the symmetric Gaussian interpolation of \cite[Lemmas 3.2--3.3]{chat}. All matrices are ordered as quadratic forms.

\begin{lemma}\label{matrix}
If $f$ is a smooth convex function with $|\nabla f|\le A$ and bounded Hessian and $G$ is a standard Gaussian vector, then
\begin{equation}\label{matrixineq}
 \Cov(\nabla f(G))\preceq 2 A\,\E\nabla^2 f(G).
\end{equation}
\end{lemma}
\begin{proof}
Let $H_s=T_{\sqrt s}(\nabla^2 f)$ for $0<s<1$. Then
\[
 \Cov(\nabla f(G))=\int_0^1 \E H_s(G)^2\,ds.
\]
Indeed, test on $v$ and expand $v\cdot\nabla f$ in orthonormal Hermites. After differentiation a coefficient of positive degree $k$ contributes its square times $k s^{k-1}$ to the integrand, and constants give zero. For a unit vector $w$, Gaussian integration by parts gives
\[
 0\le w^\mathsf{T} H_s(z) w =
 \frac{\E[(w\cdot G)(w\cdot\nabla f(\sqrt s\,z+\sqrt{1-s}\,G))]}{\sqrt{1-s}}
 \le \frac{A}{\sqrt{1-s}}.
\]
Use $H_s^2\preceq A(1-s)^{-1/2}H_s$ and average.
\end{proof}

\begin{proof}[Proof of \eqref{cov} and completion of Theorem~\ref{predict}]
First let $\beta$ be finite. Write $N=|E_L|$, $H=\nabla^2 F=\beta\Cov(X\mid J)$ and $H_u^*=T_{\sqrt{1-u}} H$. Conditional on $Y$, use Lemma~\ref{matrix} on $w\mapsto F(\sqrt{1-u}\,Y+\sqrt u\,w)/\sqrt u$. By total covariance,
\begin{equation}\label{res}
 \Cov(X\mid Y)\preceq (\beta^{-1}+2\sqrt{u N})H_u^*(Y).
\end{equation}
We claim
\begin{equation}\label{op}
 \E\|H_u^*\|_{\rm op}\le C\sqrt{V/u}\exp(-c\Phi(L,u)).
\end{equation}
For the entries at distances at most $D=\lfloor L^{1/4}\rfloor$, each entry is at most $1/\sqrt u$ in absolute value by Gaussian integration by parts against the bounded $m_e$. The maximum absolute row sum on this symmetric part is $O_d(D^d/\sqrt u)$. For the remaining entries use
\[
 \frac1V\sum_{\operatorname{dist}(e,f)>D}\E |(H_u^*)_{ef}|^2
 =\frac1V\sum_e\sum_{|\gamma|\ge1}
 \widehat m_e(\gamma)^2(1-u)^{|\gamma|-1}
 \sum_{f\notin A_e(D)}\gamma_f .
\]
This follows by differentiating before smoothing, with $0^0=1$. The factor multiplying each nonzero contribution is at most $C u^{-1}\exp(-u|\gamma|/2)$. Use the exponential-weight estimate in the proof of \eqref{near} and take the root mean square Frobenius bound. This proves \eqref{op} for large $L$, and one may enlarge constants for the bounded sizes.

In the range $\Phi(L,u)\ge1$, $(uV)^{-1/2}$ stays bounded. Thus \eqref{res} proves \eqref{cov}, uniformly for $\beta$ bounded below away from zero. At fixed $L$ take $\beta\to\infty$. Each conditional first and second moment converges by bounded convergence under the Gaussian kernel, proving \eqref{cov} for ground states. The weighted assertion follows by conditioning on $Y$, using \eqref{cov} on the centered term and Cauchy--Schwarz with \eqref{pred} on its mean.
\end{proof}

\section{Consequences}

\begin{proof}[Proof of Theorem~\ref{main}]
Write $J^j=\sqrt r\,Y+\sqrt{1-r}\,G^j$ for $j=1,2$ with the three fields independent and standard Gaussian. Use Theorem~\ref{predict} with $u=1-r$. Given $Y$, the two systems are independent. Thus the weighted estimate still applies to weights from the other system by conditioning also on that system. The norms of the bond vectors and of $B^j=(B_e^j)_{e\in E_L}$ are at most $\sqrt{dV}$. Replace $X^1$ by $B^1$ and then $X^2$ by $B^2$ in $Q_L$ with a total mean squared error at most $C\exp(-c\Phi(L,u))$.

The expectation of $V^{-1} B^1\cdot B^2$ is $(1-1/L) q(r)$ by conditional independence. To bound its variance, replace each $B_e^j$ by its projection onto the $Y$-coordinates in $A_e(D)$ on the full lattice for $D=\lfloor L^{1/4}\rfloor$. The infinite-volume form of \eqref{near} bounds the mean squared error on the average by $C\exp(-c\Phi(L,u))$. The resulting terms are bounded by one and independent for anchors farther apart than $2D$. Their average has variance at most $C_d D^d/V$. This proves \eqref{qbound}, and Jensen's inequality gives the conditional assertion. Finally $q(r)\to q(1)$ by strong continuity of Gaussian averaging on $L^2$, first on Hermite polynomials and then by density.
\end{proof}

\subsection{Where a difference at common disorder can occur}

Use degree projections $P_{\le k}$ on all disorder variables, viewing the finite cube inside the full lattice. The proof of \eqref{pred} with the unsmoothed comparison on $A_e(s)$ and \eqref{tail} gives, for $1\le k\le L^{1/8}$,
\begin{equation}\label{proj}
 \frac1V\sum_{e\in E_L}\|P_{\le k}(m_e-b_e^\beta)\|_2^2
 \le C\exp(-c\log L/k^a).
\end{equation}
Indeed \eqref{tail} passes to $b_e^\beta$ by the same finite-coefficient Jensen argument. The local error and discarded fraction are bounded by powers of $L^{-1}$. Hence for $k_L\to\infty$, $k_L=o((\log L)^p)$, at equal temperatures,
\[
 \lim_{L\to\infty}\frac1V\sum_{e\in E_L}\|P_{\le k_L}m_e\|_2^2
 =\sum_i\E (b_{e_i}^\beta)^2=q(1).
\]
For a positive temperature in dimension two, the limit of $V^{-1}\sum_e\E m_e^2$ exists by \cite[Theorem 6]{recovery}. Any excess over $q(1)$ is therefore carried above every such degree cutoff. At zero temperature the total tends to $d$. No positivity of the excess is asserted.

\subsection{Changing the boundary}

\begin{corollary}\label{surface}
At a common inverse temperature $\beta\in(0,\infty]$, use two deterministic, nonnegative and nonzero weights on the spins of the outermost layer of $\Lambda_L$, multiplying the free Gibbs weights at finite $\beta$. Write $F_1,F_2$ for the resulting log partition functions divided by $\beta$, or at zero temperature the maximum scores over the allowed configurations. Then
\[
 \Var(F_1-F_2)\le C_d\,V/(\log L)^p.
\]
\end{corollary}
\begin{proof}
In Lemma~\ref{ann} the retained tiles avoid the outermost layer. Interior gauge changes preserve the two boundary weights and the conditional laws in the tiles are pinned. The same proof therefore gives Lemma~\ref{ann}, Theorem~\ref{hermite} and \eqref{pred} separately with either boundary weight and the original $b_e^\beta$. The constants in \eqref{pred} are independent of temperature and the boundary weight. The fixed-volume gradient identities apply since a given configuration retains its bond vector under either weighting and distinct bond vectors tie with probability zero. For $m^j=\nabla F_j$, Hermite expansion yields
\[
 \frac1V\Var(F_1-F_2)
 =\int_0^1 \frac1V\E\|T_{\sqrt{1-u}}(m^1-m^2)\|_2^2\,du
 \le C_d\int_0^1\exp(-c_d\Phi(L,u))\,du .
\]
Substitution of $v=u(\log L)^p$ proves the result.
\end{proof}

The weights in Corollary~\ref{surface} are fixed before drawing the couplings. The result does not control a maximum chosen after observing the disorder. For two fully pinned boundaries a stronger surface-order bound is available by a sign change, as in the Aizenman--Fisher and Newman--Stein estimate \cite[Theorem 5.1 and Remark 5.2]{ans}. Arbitrary weights, for example free versus pinned, need not be related by such a change. On dyadic squares the perimeter method \cite[Proposition 3 and Section 4]{perimeter} gives a denominator of order $\log\log L$ under the corresponding block bounds. Here the Gaussian bond structure gives $\log L$ on every square.


\begin{thebibliography}{11}
\raggedright
\bibitem{ans} L.-P. Arguin, C. M. Newman and D. L. Stein. A relation between disorder chaos and incongruent states in spin glasses on $\Z^d$. \arxiv{1803.02308v3}.
\bibitem{perimeter} Y. R. Pei. A sharp variance bound from perimeter control and a finite-size test for spin-glass order. \DOI{10.5281/zenodo.25119675}.
\bibitem{bcg} M. Basu Roy Chowdhury and S. Ganguly. Spectral properties of the zero temperature Edwards--Anderson model. \arxiv{2507.10507v1}.
\bibitem{ground} S. Chatterjee. Spin glass phase at zero temperature in the Edwards--Anderson model. \arxiv{2301.04112v6}.
\bibitem{dhp} P. Dario, M. Harel and R. Peled. Quantitative disorder effects in low-dimensional spin systems. \arxiv{2101.01711v3}.
\bibitem{chat} S. Chatterjee. Disorder chaos and multiple valleys in spin glasses. \arxiv{0907.3381v4}.
\bibitem{cks} W.-K. Chen, H. Kim and A. Sen. Disorder chaos in short-range, diluted, and L\'evy spin glasses. \arxiv{2404.09409v4}.
\bibitem{cp} W.-K. Chen and D. Panchenko. Some examples of quenched self-averaging in models with Gaussian disorder. \arxiv{1409.2133v1}.
\bibitem{stationary} Y. R. Pei. A unique stationary law for the couplings and one spin sample in the Edwards--Anderson model. \DOI{10.5281/zenodo.25126003}.
\bibitem{recovery} Y. R. Pei. Singularity and recovery of Gibbs states in the Edwards--Anderson model. \DOI{10.5281/zenodo.25128239}.
\bibitem{joining} Y. R. Pei. Spatial averages in the Edwards--Anderson model with correlated Gaussian disorders. \DOI{10.5281/zenodo.25130236}.
\end{thebibliography}
\end{document}